\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage[margin=28mm,top=24mm,bottom=26mm]{geometry}
\usepackage[hidelinks]{hyperref}
\pdfmapfile{=lm.map}
\pdfmapfile{+symbols.map}
\hypersetup{pdftitle={Balanced semiprimes in short intervals under the Riemann hypothesis},
pdfauthor={Adam Henriksson},pdfsubject={Balanced semiprimes and the least-prime-factor sum in short intervals}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\title[Balanced semiprimes in short intervals]{Balanced semiprimes in short intervals\\under the Riemann hypothesis}
\author{Adam Henriksson}
\date{21 November 2026}
\begin{document}
\begin{abstract}
Assuming the Riemann hypothesis, we show that for every real $x\ge 9.6\cdot10^{37}$ the open interval of length $384\sqrt{x}(\log x)^2$ above $x$ contains at least $(14/3)\sqrt{x}$ distinct products of two primes of size comparable to $\sqrt{x}$. Their contribution to the sum of the least prime factor divided by the integer is at least $14/9$. For every fixed $C>0$, we also prove that the composite sum in an interval of length $C\sqrt{x}(\log x)^2$ is bounded above unconditionally and bounded away from zero under the Riemann hypothesis. We present a computer-assisted proof, verified in Lean~4, that the mean-square estimate of Chirre and Hagen implies the explicit count and weight bounds. The results have not been independently reviewed.
\end{abstract}
\maketitle

\section{Introduction}
Let $P^-(n)$ be the least prime factor of an integer $n\ge2$. Erd\H{o}s and Graham \cite[p.~92]{EG} ask whether the sum of $P^-(n)/n$ in an interval of length $C\sqrt{x}(\log x)^2$ above $x$ is bounded away from zero for some $C>0$ and all sufficiently large $x$. The interval sum in their text runs over all integers, although the preceding sum excludes primes. Tao \cite{Tao} notes that this distinction matters. A prime contributes~$1$ by itself, and under the Riemann hypothesis Cramér's prime-gap bound supplies a prime in every sufficiently large interval of this length \cite{Cramer,Dudek}. This implication for the all-integer sum is already recorded in \cite{GptErdos}.

For the composite-only interpretation, Tao \cite{Tao} points to products $pq$ in which both primes have size $x^{1/2}(\log x)^{O(1)}$, and Zhang \cite[\S1.1]{Zhang} records this observation. We count products in a narrower range, with both primes within fixed multiples of $\sqrt{x}$. If $q<p$ then $P^-(pq)/(pq)=1/p$, so a lower bound for their number gives a lower bound for the composite sum. Throughout, RH denotes the classical Riemann hypothesis. For real $x>1$ and $C>0$, write
\[
 H_C(x)=C\sqrt{x}(\log x)^2,\qquad
 \mu_C(x)=\sum_{\substack{x\le n\le x+H_C(x)\\ n\ \mathrm{composite}}}
                \frac{P^-(n)}{n}.
\]
All logarithms are natural.
\begin{theorem}\label{th:explicit}
Assume RH. For every real $x\ge9.6\cdot10^{37}$, at least $(14/3)\sqrt{x}$ distinct integers in $(x,x+H_{384}(x))$ have the form $pq$, where $p,q$ are primes and
\[
 \sqrt{x}/2<q<\sqrt{x}<p<3\sqrt{x}.
\]
These integers alone contribute at least $14/9$ to $\mu_{384}(x)$.
\end{theorem}
The count gives an explicit lower bound for the composite sum at $C=384$. For a general fixed $C>0$ the bounds take the following form.
\begin{theorem}\label{th:every}
There is an absolute constant $K$ such that, for each fixed $C>0$, we have $\mu_C(x)\le K(1+C)$ for all sufficiently large $x$ depending on $C$. Under RH, for each fixed $C>0$ there are constants $c_C>0$ and $x_C$ such that $\mu_C(x)\ge c_C$ for every real $x\ge x_C$.
\end{theorem}

Zeraoulia \cite[Proposition~4]{Zer} states a lower bound for intervals of length $C\sqrt{x}(\log x)^B$, with $B>2$, under a lower bound for the number of primes in each factor interval of length $(\log Y)^B$. At exponent~$2$, Zhang \cite[Hypothesis~1.5 and Theorem~1.7]{Zhang} obtains two-sided bounds from uniform upper and lower estimates for prime counts in short intervals. Our proof keeps $x$ fixed and varies the two intervals in which the factors are sought. An estimate for the mean square of the prime-counting error then suffices.

\section{The explicit semiprime count}
Write $\theta(y)=\sum_{p\le y}\log p$, with $p$ running over primes, and let $\pi(y)$ be the number of primes up to $y$. For $Y\ge1$ and $\delta>0$ put
\[
 J_\theta(Y,\delta)=\int_1^Y
      \big(\theta((1+\delta)v)-\theta(v)-\delta v\big)^2\,dv.
\]
Chirre and Hagen \cite[Theorem~3]{CH} prove under RH that
\begin{equation}\label{eq:chirre}
 J_\theta(Y,\delta)\le 2.5571\,\delta Y^2\log^2(2.0001/\delta)
 \qquad (Y\ge10^{13},\quad 0<\delta\le10^{-13}).
\end{equation}
They apply this estimate to sums of two primes. For products, the two intervals start at $t$ and $x/t$. The point of the proof is to find many $t$ for which both intervals contain enough primes.

\begin{proof}[Proof of Theorem~\ref{th:explicit}]
Put $N=\sqrt{x}$, $L=\log N$ and $\delta=512L^2/N$. We first check the range of \eqref{eq:chirre}. Set $B=9797\cdot10^{15}$. Since $B^2<9.6\cdot10^{37}$, we have $N\ge B$. The rational inequalities
\[
 B^{15}< (1359/500)^{656},\qquad
 1359/500<\sum_{j=0}^{6}1/j!<e
\]
give $\log B<656/15$. The function $(\log N)^2/N$ decreases for $N>e^2$, so
\[
 0<\delta\le \frac{512(\log B)^2}{B}
       < \frac{512(656/15)^2}{B}<10^{-13}.
\]
Both $2N$ and $2N/3$ exceed $10^{13}$. Also $2.0001<512L^2=\delta N$, so $0<\log(2.0001/\delta)\le L$. The only two estimates we need are therefore
\begin{equation}\label{eq:two}
 J_\theta(Y,\delta)\le 3\delta Y^2L^2,\qquad Y=2N,\;2N/3.
\end{equation}

Let $I=[3N/2,2N]$ and $J=[N/2,2N/3]$. The map $t\mapsto x/t$ takes $I$ onto $J$. Put $u=1+\delta$. In each interval call $v$ exceptional if $\theta(uv)-\theta(v)<\delta v/2$, and denote the two exceptional sets by $B_I$ and $B_J$. The absolute error $|\theta(uv)-\theta(v)-\delta v|$ is at least $3\delta N/4$ on $B_I$ and at least $\delta N/4$ on $B_J$. Writing $|E|$ for Lebesgue measure, we obtain from \eqref{eq:two}
\[
 |B_I|\le\frac{3\delta(2N)^2L^2}{(3\delta N/4)^2}=\frac N{24},
 \qquad
 |B_J|\le\frac{3\delta(2N/3)^2L^2}{(\delta N/4)^2}=\frac N{24}.
\]
For $v\in J$ the inverse map has derivative of absolute value $x/v^2\le4$. Thus at most $4|B_J|$ of $I$, in measure, maps into $B_J$. The set $G$ of $t\in I$ for which neither $t$ nor $x/t$ is exceptional satisfies
\begin{equation}\label{eq:good}
 |G|\ge N/2-|B_I|-4|B_J|\ge 7N/24.
\end{equation}

Let $A(v)=\pi(uv)-\pi(v)$. For $t\in G$ and $v=t$ or $v=x/t$, the primes counted by $A(v)$ are below $3N$. Hence $A(v)\log(3N)\ge\theta(uv)-\theta(v)\ge\delta v/2$. Using $t(x/t)=N^2$ and $\log(3N)\le2L$ gives
\begin{equation}\label{eq:incidence}
 \int_I A(t)A(x/t)\,dt\ \ge\ |G|\frac{\delta^2N^2}{4\log^2(3N)}
 \ \ge\ \frac{7N}{24}\,\frac{\delta^2N^2}{16L^2}.
\end{equation}
For a fixed pair $(p,q)$, the conditions $t<p\le ut$ and $x/t<q\le ux/t$ hold precisely on
\[
 I\cap[p/u,p)\cap(x/q,ux/q].
\]
A pair counted anywhere in $I$ has $p\le 2uN$. Its contribution to the integral is therefore at most $p-p/u=\delta p/u\le2\delta N$. Moreover,
\[
 N/2<q\le 2uN/3<N<3N/2<p\le2uN<3N .
\]
Thus the larger factor determines the order of the pair, and unique factorization gives a different integer for each pair. Dividing \eqref{eq:incidence} by $2\delta N$ bounds the number of these integers below by
\[
 \frac{7N}{24}\,\frac{\delta^2N^2}{16L^2}\,\frac1{2\delta N}
       =\frac{14}{3}N .
\]
Since $0<\delta<1$, each product satisfies
\[
 x<pq\le (1+\delta)^2x < x+3\delta x=x+H_{384}(x).
\]
Finally $P^-(pq)/(pq)=1/p\ge1/(3N)$. Summing over the products gives $14/9$.
\end{proof}

The supplement gives another choice of explicit constants from the mean-square estimate of Cully-Hugill and Dudek \cite[Theorem~1]{CD}. For $x\ge10^{42}$ it gives at least $1024\sqrt{x}$ balanced products in an interval of length $98304\sqrt{x}(\log x)^2$ above $x$.

\noindent\textit{Formal verification.}
Lean verifies the implication from \eqref{eq:chirre} to Theorem~\ref{th:explicit}, with \eqref{eq:chirre} supplied as a hypothesis. Its derivation from RH is the published theorem of Chirre and Hagen. A second formal proof starts from their estimate for $\psi$ \cite[Theorem~2]{CH} at the two values of $Y$ in \eqref{eq:two}. The passage from prime powers to primes in that proof adapts Hubbard's LeanLab code \cite{LeanLab}. The proof of Theorem~\ref{th:every} in Sections~\ref{sec:lower} and~\ref{sec:upper} has not been formalized in Lean.

\section{The lower bound for fixed \texorpdfstring{$C$}{C}}\label{sec:lower}
For small $C$ we allow the two primes to have different sizes. We use the following unconditional estimate for the smaller prime.
\begin{lemma}\label{lem:supply}
Put $A_h(s)=\pi(s+h)-\pi(s)$. There is an absolute $S_0$ such that for all $S\ge S_0$ and all real $h$ with $2\log S\le h\le S/4$,
\begin{equation}\label{eq:moment}
 \int_S^{2S} A_h(s)^2\,ds\le 132Sh^2/(\log S)^2.
\end{equation}
The set of $s\in[S,2S]$ for which $A_h(s)\ge h/(4\log S)$ has measure at least $bS$, where $b=1/2500$.
\end{lemma}
\begin{proof}
Let $\psi(y)=\sum_{p^a\le y}\log p$, summed over primes $p$ and integers $a\ge1$. We use Gallagher's moment estimate in the form proved by Bazzanella, Languasco and Zaccagnini \cite[Lemma~4]{BLZ} using Klimov's sieve bound. With $k=2$, $\varepsilon=1$ and $P_2(z)=2z+8z^2$, it gives
\[
 \sum_{m\le X}(\psi(m+j)-\psi(m))^2\le X\big((\log X)^2+2j\log X+8j^2\big)
\]
for all $X\ge X_0$ and every integer $1\le j\le X$. Here we use Lemma~4 with a single threshold $X_0=X_0(k,\varepsilon)$ for all $1\le j\le X$. The authors state the range of $j$ and leave the dependence of the sufficiently large $X$ implicit. Theorem~\ref{th:every} uses only the existence of a uniform second-moment constant and a positive proportion of good starts. Take $X=\lceil2S\rceil$ and $j=\lceil h\rceil+1$, so $\log X\le j\le2h$ and $j\le X$. For $m=\lfloor s\rfloor$, each prime counted in $A_h(s)$ has weight at least $\log S$ in $\psi(m+j)-\psi(m)$. The set of $s$ with $\lfloor s\rfloor=m$ has length at most one. Summing over $m$ gives \eqref{eq:moment} since $11Xj^2\le132Sh^2$.

Each prime in $(5S/4,2S]$ contributes $h$ to the first moment. The prime number theorem thus gives
\[
 \int_S^{2S} A_h(s)\,ds\ge h\big(\pi(2S)-\pi(5S/4)\big)\ge Sh/(2\log S).
\]
Let $E=\{s\in[S,2S]:A_h(s)\ge h/(4\log S)\}$. Its complement contributes at most $Sh/(4\log S)$, so $\int_E A_h(s)\,ds\ge Sh/(4\log S)$. Cauchy--Schwarz and \eqref{eq:moment} now give $|E|\ge S/(16\cdot132)=S/2112>bS$.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{th:every}]
Given $C>0$, fix $r\ge\max(2,192/(bC))$. Write $N=\sqrt{x}$, $L=\log N$ and set
\[
 S=N/(2r),\qquad T=rN,\qquad \eta=CL^2/N,\qquad h=\eta S.
\]
Since $r$ is fixed and $h=CL^2/(2r)$, all sufficiently large $N$ satisfy $2\log S\le h\le S/4$. For $S\le s\le2S$, the second interval starts at $v=x/s\in[T,2T]$, since $x=2ST$. Apply \eqref{eq:chirre} at $Y=2T$ and $\delta=\eta$. We have $0<\eta\le10^{-13}$, $Y\ge10^{13}$ and $0<\log(2.0001/\eta)\le L$. The set of $v\in[T,2T]$ where $\theta((1+\eta)v)-\theta(v)<\eta v/2$ has measure at most
\[
 3\eta(2T)^2 L^2/(\eta T/2)^2=48L^2/\eta.
\]
Under $s=x/v$ this set has preimage of measure at most
\[
 \frac{x}{T^2}\frac{48L^2}{\eta}=\frac{96S}{Cr}\le\frac{bS}{2}.
\]
Lemma~\ref{lem:supply} gives a set of measure at least $bS$ on which $A_h(s)\ge h/(4\log S)$. After removing this preimage, a set of measure at least $bS/2$ remains.

For each such $s$ there are at least $h/(4L)$ primes $q\in(s,s+h]$ and at least $\eta T/(4L)$ primes $p\in(v,(1+\eta)v]$, since $\log S\le L$ and $\log(3T)\le2L$. A fixed pair $(q,p)$ can occur only for $q-h\le s<q$, an interval of length $h$. Moreover $q\le 2S+h\le 9N/(8r)<N$ and $N<p\le(1+\eta)2T<3T$. Integrating the product of the two counts over the good set and dividing by $h$ gives at least
\[
 bS\eta T/(32L^2)=bCN/64
\]
distinct products. Since $h\le\eta s$, each lies in $(x,(1+\eta)^2x]$. For $\eta\le1$, the excess is at most $3\eta x=3CN L^2\le H_C(x)$. Each has weight $1/p\ge1/(3T)$. Hence $\mu_C(x)\ge bC/(192r)$.
\end{proof}

\section{The unconditional upper bound}\label{sec:upper}
\begin{proof}[Proof of the upper bound in Theorem~\ref{th:every}]
With $N=\sqrt{x}$ and $L=\log N$, put $H=H_C(x)$, $d=H/x$ and $y=N/(CL)$. A prime $p\le y$ divides at most $H/p+1$ integers in $[x,x+H]$. By the prime number theorem $\pi(y)\ll y/\log y$, and $\log y\sim L$ for fixed $C$. The total weight from least prime factors at most $y$ is therefore at most
\[
 \sum_{p\le y}\frac{p}{x}\left(\frac Hp+1\right)
 \ll d\frac{y}{\log y}+\frac{y^2}{x\log y}\ll1
\]
for large $x$ depending on $C$. For sufficiently large $x$, we have $y^3>x+H$. Every remaining composite thus has exactly two prime factors, counted with multiplicity. Write it as $pq$ with $y<p\le q$. Group the smaller primes in intervals $(S,2S]$, where $S=2^j y$, $j\ge0$, and put $T=x/S$. Only values $S\le\sqrt{x+H}\le2N$ can contribute.

For $t\in[S/2,2S]$ write $v=x/((1+d)t)$. Let $A(t)$ count primes in $(t,(1+d)t]$ and $B(v)$ count primes in $(v,(1+d)^2v]$. If $S<p\le2S$ and $x\le pq\le(1+d)x$, this pair contributes to $A(t)B(v)$ for every $p/(1+d)<t<p$. Indeed $q\ge x/p>v$ and $q\le(1+d)x/p<(1+d)^2v$. For $d\le1$ this interval lies in $[S/2,2S]$ and its length is $dp/(1+d)\ge dS/2$. This also covers $p=q$ and products at either endpoint.

On this range the first prime interval has length at most $2dS$. The variable $v$ lies in $[T/4,2T]$, its prime interval has length at most $6dT$, and $|dt/dv|\le16S/T$. Since $S\ge N/(CL)$ and $S\le2N$, we have $dS\ge4L$ and $dT\ge2CL^2$. Split the two ranges into intervals $[U,2U]$ starting at $S/2,S$ and $T/4,T/2,T$, respectively. The bounds on $S$ imply $L/2\le\log U\le2L$ uniformly for large $x$ depending on $C$. We may take $d\le1/96$ and $3CL\ge1$. Then $2dS$ lies between $4L$ and $S/8$, and $6dT$ between $4L$ and $T/16$. On every dyadic interval the respective fixed length thus lies in $[2\log U,U/4]$. Lemma~\ref{lem:supply} and the inverse derivative bound give
\[
 \int_{S/2}^{2S}A(t)^2\,dt\ll S(dS)^2/L^2,\qquad
 \int_{S/2}^{2S} B\!\left(\frac{x}{(1+d)t}\right)^2dt\ll S(dT)^2/L^2.
\]
If $M_S$ is the number of pairs in this band, the interval of length at least $dS/2$ found above gives
\[
 \frac{dS}{2}\,M_S
 \le\int_{S/2}^{2S} A(t)B\!\left(\frac{x}{(1+d)t}\right)\,dt
 \ll \frac{S(dS)(dT)}{L^2}
\]
by Cauchy--Schwarz. It follows that $M_S\ll dST/L^2=4CN$. Each product has weight $1/q=p/(pq)\le 2S/x$. The values of $S$ form a geometric progression with sum at most $4N$, so these bands contribute $O(C)$ in all. Together with the $O(1)$ from $p\le y$, this proves the upper bound.
\end{proof}

\appendix
\section{Supplementary proofs}

\subsection{A disjoint counting proof with the constants of Theorem~\ref{th:explicit}}

Let $N$, $I$, $\delta$ and $A$ be as in the proof of Theorem~\ref{th:explicit}, and put $w=2\delta N$ and $F(t)=A(t)A(x/t)$. Let $M$ be the number of distinct products in the interval and prime ranges of that theorem. For each $0\le a<w$ consider the starts $t\in I\cap(a+w\mathbb Z)$. The intervals $(t,(1+\delta)t]$ at these starts are disjoint. Indeed, if $t'>t$ is another start, then $t'\ge t+w\ge(1+\delta)t$. The open left endpoint also takes care of equality. At a single start the two prime ranges are disjoint, so unique factorization counts $F(t)$ different products. Across different starts the larger primes are distinct. Thus $\sum_t F(t)\le M$ at every shift, including shifts on interval boundaries.

Integrating in $a$ and translating each lattice term gives

\[
 wM\ \ge\ \int_0^w\sum_{k\in\mathbb Z}\mathbf 1_I(a+kw)F(a+kw)\,da
 \ =\ \int_I F(t)\,dt
 \ \ge\ \frac{7N}{24}\,\frac{\delta^2N^2}{16(\log N)^2}.
\]

Here the sum is understood as restricted to $a+kw\in I$, so only finitely many terms arise. Dividing by $w$ gives $M\ge(14/3)N$. Each product has weight at least $1/(3N)$, so their total weight is at least $14/9$. Both endpoints are strict: $x<pq\le(1+\delta)^2x<(1+3\delta)x$ because $0<\delta<1$.

At the cutoff of Theorem~\ref{th:explicit}, the restriction $\delta\le10^{-13}$ is nearly binding. On the decreasing branch $N>e^2$, the unique solution of $512(\log N)^2/N=10^{-13}$ lies between $9790103351710472581$ and $9790103351710472582$. Squaring these bounds shows that $9.6\cdot10^{37}$ exceeds the corresponding threshold in $x$ by about $0.16055\%$. The verifier bounds the logarithms with the series for $2\operatorname{arctanh} z$ and a geometric bound for its tail.

\subsection{A fixed-length argument}

Let \(N=\sqrt{x}\), \(I=[3N/2,2N]\) and \(J=[N/2,2N/3]\). The map \(t\mapsto x/t\) takes \(I\) onto \(J\), and the inverse derivative has absolute value at most 4. Write \(P^-(n)\) for the smallest prime factor of \(n\). We prove the existence of admissible constants using fixed-length factor intervals. For some absolute \(D\), Proposition~1 of Grenié, Molteni and Perelli \cite{GMP}, specialized to the number field \(\mathbb Q\), gives under RH

\[
 \int_Y^{2Y}|\psi(v+h)-\psi(v)-h|^2\,dv
 \le D Y(h+\log^2Y)\log^2Y
\]

for all sufficiently large \(Y\) and \(2\le h\le Y\). Here \(\psi(y)=\sum_{p^a\le y}\log p\).

Take \(h=K\log^2 N\) with fixed \(K\ge\max(1,192D)\). On each of \([N,2N]\) and \([N/2,N]\), the starts with a \(\psi\)-increment below \(h/2\) have measure at most \(8DY/K\), with \(Y=N,N/2\) respectively. On \(I\), the union of these exceptions and the reciprocals of the second set has measure at most \(24DN/K\le N/8\). Let \(G\) be the set of starts in \(I\) giving two large increments. Then \(|G|\ge N/4\).

For \(v\in[N/2,2N]\), the interval \((v,v+h]\) has at most one integer \(a\)-th power for each \(a\ge2\), once \(N\) is sufficiently large. Indeed consecutive \(a\)-th powers in the interval would be separated by at least \((N/2)^{(a-1)/a}\ge\sqrt{N/2}>h\). The total higher-prime-power weight in such an interval is therefore at most

\[
  \log(3N)\sum_{2\le a\le\log(3N)/\log 2}\frac1a
  =O(\log N\log\log N)=o(h).
\]

Each good interval then contains at least \(h/(4\log(3N))\) primes. Choose a shift \(a\in[0,h)\) for which the grid \(a+h\mathbb Z\) meets \(G\) at least \(N/(4h)\) times. Such a shift exists because

\[
 \int_0^h \sum_{k\in\mathbb Z}\mathbf 1_G(a+kh)\,da=|G|.
\]

The intervals \((t,t+h]\) for these grid starts are disjoint. At each start there are at least \(h^2/(16\log^2(3N))\) pairs. For large \(N\) we have \(x/t+h<N<t\) and \(t+h<3N\). Different starts give different larger prime factors, and each product has a unique factorization. There are at least \(Nh/(64\log^2(3N))\) distinct products. Each belongs to \((x,x+4Nh]\), since \((t+h)(x/t+h)=x+h(t+x/t)+h^2\), \(t+x/t\le 8N/3\), and \(h\le N\) for large \(N\). Each contributes at least \(1/(3N)\). As \(\log(3N)\le2\log N\), the total weight is at least \(K/768\), uniformly in all sufficiently large \(x\), and \(4Nh=K\sqrt{x}(\log x)^2\).

\subsection{A second explicit choice of constants}

Under RH, Theorem~1 of Cully-Hugill and Dudek \cite{CD} gives

\[
 \int_1^Y\!\left|\theta((1+\delta)v)-\theta(v)-\delta v\right|^2\,dv
 <202\delta Y^2\log^2Y
\]

for \(Y\ge10^8\) and \(0<\delta\le10^{-8}\). Fix \(x\ge10^{42}\). In the proof of Theorem~\ref{th:explicit}, use \(\delta=131072L^2/N\) with \(L=\log N\). The function \(L^2/N\) decreases for \(N>e^2\) and \(131072\cdot63^2/10^{21}<10^{-8}\). For \(Y=2N,2N/3\) one has \(\log Y\le2L\). Thus the coefficient in the mean-square bound \(3\delta Y^2L^2\) can be replaced by \(808\). The same applications of Chebyshev give \(|B_I|,|B_J|\le (64\cdot808/9)L^2/\delta\). At least

\[
 N\left(\frac12-\frac{320\cdot808}{9\cdot131072}\right)>N/4
\]

units of \(t\) give two good starts. The incidence argument then gives at least \(\delta N^2/(128L^2)=1024N\) distinct products, with weight at least \(1024/3\), in \((x,x+98304\sqrt{x}(\log x)^2]\).

\section*{Use of AI tools}
The research, the programs and a draft of this paper were developed with the assistance of AI models. The main AI contributions to the proof came from GPT-6.2 Astra. The author is responsible for the content.

\end{document}